\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Prime obstructions and translated congruences for the level-eleven period},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Laurent periods, prime congruences, polynomial translations, level eleven}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\CT}{\operatorname{CT}}

\newcommand{\ind}{\mathbf{1}}

\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Prime obstructions at level eleven]{Prime obstructions and translated congruences\\ for the level-eleven period}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\subjclass[2020]{Primary 11B50, 11A07. Secondary 11N37, 11B37}
\keywords{Laurent periods, prime congruences, polynomial translations, level eleven}
\begin{abstract}
For the level-eleven period $T$ we study primes satisfying
$T(p)\equiv4\pmod{p^2}$. We express the obstruction at odd primes
by a truncated logarithmic sum. Its coefficients satisfy congruences
of order $3r$ at primes at least five and order $3r-1$ at three.
For a translation uniform in an interval we obtain a normal law
for the number of hits, a joint comparison for their valuations
and first digits, and exponential gaps on the double logarithmic
scale. An exact correlation at a prime-dependent lag recovers
the count for a prescribed translation. Infinitude and relative
density zero for the original period remain open.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{sec:introHits19}

\subsection{The level-eleven period and its obstruction}

Let $\CT$ extract the coefficient of $x^0y^0z^0$. We use the
Laurent polynomial of (2.1)\,\cite{P05},
\[
 f=\frac{(1+x)(1+y)}{z}+z(1+x^{-1})(1+y^{-1})
       +x+y+x^{-1}+y^{-1}+(xy)^{-1}+4.
\]
By the period identity of Campbell~\cite[Lemma~1]{Campbell},
$T(n)=\CT f^n$ is Cooper's level-eleven sequence
\cite[Table~7]{Cooper}. An alternative Euler certificate
is given in Proposition~2.1\,\cite{P05}. In particular $T(0)=1$,
$T(1)=4$ and $T(2)=28$.

For integral $a$ write
\[
 T_a(n)=\CT(f+a)^n,\qquad D_p(a)=T_a(p)-4-a.
\]
A \emph{hit} at $p$ means $p^2\mid D_p(a)$. The terminology
is motivated by a first-order formula proposed for odd primes
at $a=0$ in \cite{Bajaj}. To see the reduction, put $g=f+a$,
let $Y=(x,y,z)$ and write $g(Y)^p=g(Y^p)+pE(Y)$ with $E$
integral. Every nonzero lattice point of the Newton polytope
of $g$ is an extreme point of coefficient one, by
Lemma~2.2\,\cite{P05}. Changing the constant coefficient
does not affect that fact since zero is already in the convex
hull of the nonzero exponents.
A term of $g^p$ at exponent $pv$ with $v\ne0$ can arise only
by choosing $v$ in every factor, by extremality. Thus among
the coefficients of $pE$ at exponents divisible by $p$ the
only possible nonzero one is its constant term $D_p(a)$.
In the binomial expansion of $(g(Y^p)+pE)^n$ all powers
of $pE$ of degree at least two vanish modulo $p^2$.
Taking the constant term of the remaining two terms gives
\[
 T_a(pn)-T_a(n)\equiv nT_a(n-1)D_p(a)\pmod{p^2}.
\]
A hit therefore gives the congruence for every index. Conversely
the test at $n=1$ is precisely the hit condition.

\begin{introtheorem}[Recovering the fixed count]\label{intro:recover19}
For every odd prime $p$ write $I_p(a)={\bf1}_{p^2\mid D_p(a)}$.
For all integers $H\ge X\ge2$, the number $N_0(X)$ of primes
$p\le X$ with $p^2\mid D_p(0)$ satisfies
\[
 N_0(X)=1+\sum_{2<p\le X}
   \frac{\sum_{n=1}^H I_p(n^2) I_p((n+p)^2)}
        {\lfloor H/p\rfloor}.
\]
\end{introtheorem}
For $X=2$ the sum is empty and $D_2(0)=28-4=24$ is
divisible by four. For $X\ge3$ Theorem~\ref{th:IVlaw18} proves
the equality and gives error estimates for two averages without
the floor normalization.
The equality isolates the contribution of the critical residue
of the quadratic map.

\subsection{One fixed translation}

For $a=0$ the known hits $2,59,5581$ were singled out by
Cooper~\cite[Section~11.1]{Cooper}. The harmonic recurrence
below tests every odd prime through $2\,100\,000$.
\begin{conjecture}[Further primes at level eleven]\label{conj:future11}
The set of primes $p$ for which $T(p)\equiv4\bmod p^2$
is infinite and has relative density zero among the primes.
\end{conjecture}
The two clauses are separate predictions. A model assigning a
uniform value in $\F_p$ to $(T(p)-4)/p$ would assign probability
$1/p$ to a hit. The sum of those probabilities diverges, while
their average tends to zero. There is no equidistribution or
independence assertion here. Even the existence of a fourth
prime is undecided by the finite calculation.

Cooper \cite[Section~11.1]{Cooper} tested primes below $10^4$.
The search in \cite[Section~1]{Bajaj} checked the obstruction at
$n=1$ for odd primes below $30\,000$. Formula~(1.3)\,\cite{P05}
supplies the implication from that test to all indices
regardless of a search limit.

At level eleven Theorem~\ref{lev:criterion} expresses the fixed
obstruction as a truncated logarithmic series attached to one
rational sequence. Theorem~\ref{lev:lift} proves a prime-power
congruence for its coefficients of order $3r$ at every prime
$p\ge5$, and of order $3r-1$ at $3$.

\subsection{Variable translations and recovery of a fixed value}

For uniform $a$ in an interval of $H$ consecutive integers,
Theorem~\ref{th:translatedlaw13} gives a normal limit for the
number of hits through $\sqrt H$. In
Theorem~\ref{th:progressIV16} the progression step may contain
arbitrarily high powers of small primes. At the remaining
primes the derivative in $a$ is $-1$ modulo $p$. This gives
one successful lift over each first digit and makes it possible
to prescribe marks and depths simultaneously. We compare those
lists with an independent model in Theorem~\ref{th:lawIV17}
and derive the gap law in Corollary~\ref{cor:gapsIV17}.

A different calculation applies to two square arguments separated
by the lag $p$. At odd primes a simultaneous hit forces the
input to be divisible by $p$, and both square arguments then
reduce to zero modulo $p^2$. Theorem~\ref{th:IVlaw18} turns
this observation into an exact reconstruction. It leaves the
growth rate of the reconstructed count undecided.

\subsection*{Proof strategy and dependencies}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.05cm,minimum height=1.17cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (x00) at (0.00,0.00) {Fixed Laurent period \cite{Campbell}};
\node[n] (x01) at (4.92,0.00) {Marked monomial and harmonic sum};
\draw[arr] (x00) -- (x01);
\node[m] (x02) at (9.84,0.00) {Prime test and lift};
\draw[arr] (x01) -- (x02);
\node[e] (x10) at (0.00,-1.65) {Variable translation};
\node[n] (x11) at (4.92,-1.65) {Digit lifting and a sieve};
\draw[arr] (x10) -- (x11);
\node[m] (x12) at (9.84,-1.65) {Joint law and gaps};
\draw[arr] (x11) -- (x12);
\end{tikzpicture}
\caption{The first argument keeps the translation fixed. The second averages over an interval. Dashed boxes give the inputs and shaded boxes give the conclusions.}
\end{figure}

\section{The number of exceptional primes under integral translation}
\label{sec:translatedlaw13}

For an integer $a$ put $T_a(n)=\CT(f+a)^n$, so $T_0=T$ and
$T_a(1)=4+a$. The following result gives a distribution theorem
in this family. It does not assign a probability to the particular
integer $a=0$.

\begin{theorem}\label{th:translatedlaw13}
Let $a$ be uniform in any interval of $H$ consecutive integers.
Write $Z_H(a)$ for the number of primes $p\le\sqrt H$ at which
$T_a(pn)\equiv T_a(n)\bmod p^2$ for every $n\ge1$.
Uniformly in the starting point of the interval,
\[
 \mathbb E Z_H=\log\log H+O(1),\qquad
 \frac{Z_H-\log\log H}{\sqrt{\log\log H}}
       \ \longrightarrow\ \mathcal N(0,1)
           \quad\text{in distribution}.
\]
For every fixed $k\ge3$ the number of primes $p\le\sqrt H$
for which $T_a(p)\equiv4+a\bmod p^k$ converges in distribution
to a sum of independent Bernoulli variables with probabilities
$p^{1-k}$.
\end{theorem}
\begin{proof}
The nonzero vertices and their coefficients are unchanged.
Proposition~3.1\,\cite{P05} reduces the first event to
$D_p(a)=T_a(p)-4-a\equiv0\bmod p^2$. For $k\ge3$ we consider
only the test at index one.

\emph{The digits.} The polynomial
$D_p(X)=\sum_{i=0}^p\binom pi T(i)X^{p-i}-4-X$
vanishes as a function modulo $p$ and has derivative
$p\,\CT(f+X)^{p-1}-1\equiv-1\bmod p$.
If $p^j\mid D_p(u)$ with $j\ge1$, then
\[
 D_p(u+p^j v)\equiv D_p(u)-p^j v\pmod{p^{j+1}} .
\]
Thus each of the $p$ first digits admits exactly one lift at
every precision, obtained by taking $v\equiv D_p(u)/p^j\bmod p$.
For a finite set of primes with product $d$, the simultaneous
event at precision $k$ occupies $d$ classes modulo $d^k$ by
the Chinese remainder theorem. Its probability on our interval
is $d^{1-k}+O(d/H)$ since each class has counting error at most one.
In particular at $k=2$ summing the errors up to $\sqrt H$ costs
$O(1)$. The mean follows by the prime harmonic sum estimate
$\sum_{p\le x}1/p=\log\log x+O(1)$.

\emph{The Gaussian limit.}
Write $L=\log\log H$ and $y=H^{1/L}$ for sufficiently large $H$.
The expected number discarded between $y$ and $\sqrt H$ is
$O(1+\log L)$ by the same calculation, so divided by $\sqrt L$
it tends to zero in probability. Compare the sum up to $y$ with
independent indicators of means $1/p$. For every fixed positive
integer $j$ their raw moments of order $j$ differ by at most
$O_j(y^{2j}/H)$. Indeed there are at most $y^j$ ordered tuples,
and removing repetitions leaves a product $d\le y^j$.
This bound still tends to zero after multiplication by any fixed
power of $L$, so it transfers the centered, scaled moments as well.

For the independent sum the variance is
$\sum_{p\le y}(1/p-1/p^2)=L+O(1+\log L)$.
In a centered moment, singletons vanish and each block of
multiplicity at least two contributes at most $2/p$ in absolute
value. Partitions with fewer than $j/2$ blocks therefore give
$o(L^{j/2})$. When $j$ is even the pair partitions each give
$L^{j/2}(1+o(1))$: allowing coincident primes in this product
changes the sum by $O_j((1+L)^{j/2-2})$ for $j\ge4$ because
$\sum_p 1/p^2<\infty$. This gives the Gaussian moments, which
determine their distribution. Replacing the truncated mean by
$L$ changes the normalized variable by $o(1)$, proving the limit.

\emph{The higher precisions.}
For fixed $k\ge3$ the joint probabilities for any finite set of
primes converge to the independent ones by the digit count and
inclusion-exclusion. The expected tail above $M$ is bounded by
\[
 \sum_{p>M}p^{1-k}+\frac{1}{H}\sum_{p\le\sqrt H}p .
\]
The second term is $O(1/\log H)$ by the elementary Chebyshev
bound. The first tends to zero as $M$ tends to infinity. The
independent limiting sum is finite almost surely by the same
summability. Truncating and then letting $M$ tend to infinity
proves the claim.
\end{proof}

In particular a proportion tending to one of the translations in
these intervals has a prime count asymptotic to $\log\log H$
in the stated range, in the sense of convergence of the ratio
to one in probability. A single prescribed translation, including
zero, can lie in the exceptional set at every scale.
Conjecture~\ref{conj:future11} has two separate unresolved clauses.
\section{A harmonic criterion at the prescribed value}\label{lev:fixed}

We return to the single polynomial~(2.1)\,\cite{P05}. Its obstruction at
all odd primes can be read from one sequence of rational numbers.
We shall also prove a prime-power congruence for this sequence.
For an indeterminate $w$ put
\[
 f_w=f+(w-1)(xy)^{-1},\qquad U_w(N)=\CT f_w^N.
\]
Thus $w$ records the multiplicity of a single monomial and
$U_1(N)=T(N)$. Write $(t)_j=\prod_{i=0}^{j-1}(t+i)$, with empty
product one. Define $\beta_m$ for $m=n+1\ge1$ by
\begin{equation}\label{lev:beta}
 \frac{\beta_{n+1}}{n+1}
 =\sum_{b+c=n}
 \frac{(3/2)_{n+b}(3/2)_{n+c}}
 {4^n(2b+1)(2c+1)b!\,c!\,n!\,(n+1)!}.
\end{equation}
Here and below the summation indices are nonnegative unless
otherwise indicated. The first four $\beta_m$ are
$1,15/16,1015/1024,1155/1024$.

\begin{theorem}\label{lev:criterion}
For every odd prime $p$ the following congruences hold
coefficientwise in $\Z_p[w]$.
\begin{equation}\label{lev:criterionform}
 \frac{U_w(p)-4}{p}
 \equiv\sum_{m=1}^{\lfloor p/3\rfloor}\frac{\beta_m}{m}w^m
 \equiv\sum_{m=1}^{p-1}\frac{\beta_m}{m}w^m
 \pmod p.
\end{equation}
In particular, fix $N\ge1$ and write
$\sum_{m=1}^N\beta_m/m=A_N/B_N$ in lowest terms.
For every prime $N<p<3(N+1)$ with $p$ odd, the congruence
$T(p)\equiv4\bmod p^2$ is equivalent to $p\mid A_N$.
\end{theorem}

\begin{proof}
We first track the monomial in Campbell's double sum
\cite[Lemma~1]{Campbell}. To make the permutation in
Section~2\,\cite{P05} explicit, put
\[
 \Lambda_w(x,y,z)=
 \frac{(x+y+xy+yz)(x+z+xz+yz)}{xyz}+\frac{w}{yz}.
\]
Expansion gives $f_w(x,y,z)=\Lambda_w(z,x,y)$. A permutation of
the variables preserves the constant term. In $\Lambda_w^N$ take
$a$ copies of $w/(yz)$ and set
$r=N-a$. We must extract $x^r y^N z^N$ from
\[
 \big(x(1+y)+y(1+z)\big)^r
 \big(x(1+z)+z(1+y)\big)^r.
\]
Choose $x$ exactly $j$ times in the first factor and $k$ times
in the second. Then $j+k=r$. After removing $x^r$ the remaining
monomial and powers are $y^k z^j(1+y)^{2j}(1+z)^{2k}$.
The two required exponents in the powers are $j+a$ and $k+a$.
Hence
\begin{equation}\label{lev:marked}
 U_w(N)=\sum_{0\le 3a\le N}w^a\binom Na
 \sum_{\substack{j+k=N-a\\j,k\ge a}}
 \binom{N-a}j^2\binom{2j}{j-a}\binom{2k}{k-a}.
\end{equation}

Let $N=p$ and $h=(p-1)/2$. At $a=0$ each interior term has
$p^2\mid\binom pj^2$. The two endpoints contribute
\[
 2\binom{2p}p=4\prod_{i=1}^{p-1}(1+p/i)
 \equiv4\left(1+p\sum_{i=1}^{p-1}i^{-1}\right)
 \equiv4\pmod{p^2},
\]
by pairing $i$ and $p-i$. For $a>0$ the outer binomial contributes
one factor of $p$. Since $j+a=p-k<p$ and $k+a=p-j<p$,
a further factor occurs if $j>h$ or $k>h$.
In the remaining terms put
\[
 j=h-b,\quad k=h-c,\quad b+c=a-1=n.
\]
After division by $p$, cancellation of one copy of the middle
binomial and Wilson's theorem give the summand modulo $p$ as
\[
 -\frac{1}{a!}\binom{p-a}{j}
 \frac{(2j)!(2k)!}
 {j!\,k!\,(j-a)!\,(k-a)!\,(p-k)!\,(p-j)!}.
\]
To simplify it, Wilson's theorem and $h\equiv-1/2$ give
\[
 \begin{aligned}
 j!(p-j)!&\equiv(-1)^j j,&
 (2j)!&\equiv-\frac1{(2b)!},\\
 \frac1{(h-s)!}&\equiv\frac{(-1)^s(1/2)_s}{h!}
 \quad(0\le s\le h),&
 \frac1{(h!)^2}&\equiv(-1)^{h+1}.
 \end{aligned}
\]
The first row applies also to $k,c$. In particular
\[
 \binom{p-a}{j}\equiv
 \frac{(-1)^a}{(a-1)!}
 \frac{(-1)^{b+c}(1/2)_b(1/2)_c}{(h!)^2}
 \equiv\frac{(-1)^h(1/2)_b(1/2)_c}{(a-1)!}.
\]
The other two inverse factorials use $s=b+a,c+a$.
Since $j+k+b+c=2h$, the combined sign is
\[
 (-1)^{1+h+j+k+b+c+2a+h+1}=(-1)^{4h+2a+2}=1.
\]
Using $4jk\equiv(2b+1)(2c+1)$,
$(1/2)_b/(2b)!=1/(4^b b!)$ and
$2(1/2)_{b+a}=(3/2)_{n+b}$ yields the summand of
\eqref{lev:beta}.

For completeness, a pair with $b+a>h$ has a factor $p$ in
$(3/2)_{n+b}$, and likewise for $c$. For $1\le a<p$ the only
possible odd-prime denominator at this prime is $2b+1=p$ or
$2c+1=p$. At most one occurs, since $n\le p-2$. If one occurs
then $n\ge h$ and both rising factorials contain $p$, so the
summand still vanishes. This proves that restoring all omitted
pairs is legitimate. When $3a>p$ the inequalities $b+a\le h$
and $c+a\le h$ cannot both hold, since their sum would give
$3a-1\le p-1$. This proves both congruences. The claimed prime
interval follows from $\lfloor p/3\rfloor\le N\le p-1$ and
$p\nmid B_N$.
\end{proof}

\subsection{Prime-power arithmetic of the harmonic coefficients}

For odd $k>0$ and $m\ge1$ define
\[
 Q(m,k)=\frac{(2m+k-1)!}
 {((2m+k-1)/2)!\,((k-1)/2)!\,m!}.
\]
This is a multinomial coefficient. With $k=2b+1$ and $l=2c+1$,
the formula $(3/2)_s=2(2s+2)!/(4^{s+1}(s+1)!)$ gives
\begin{equation}\label{lev:Q}
 \beta_m=\sum_{\substack{k+l=2m\\k,l>0\ {\rm odd}}}D(m;k,l),
 \qquad
 D(m;k,l)=4^{3-4m}\frac{m^2}{kl}\,Q(m,k)Q(m,l).
\end{equation}
Indeed $s=m-1+b$ gives $2s+2=2m+k-1$, and the two factors
$m!$ in the multinomials leave $m^2$ after multiplication of
\eqref{lev:beta} by $m$.

\begin{theorem}\label{lev:lift}
Every $\beta_m$ belongs to $\Z[1/2]$. For every odd prime $p$,
integer $r\ge1$ and $u\ge1$,
\[
 \beta_{up^r}\equiv\beta_{up^{r-1}}\pmod {p^{3r-\delta_p}},
 \qquad \delta_3=1,\qquad \delta_p=0\quad(p\ge5).
\]
The loss at $p=3$ is necessary in general since
$\beta_3-\beta_1=-9/1024$.
\end{theorem}

\begin{proof}
Fix $p$ odd. We first show that each individual term satisfies
\begin{equation}\label{lev:termval}
 v_p(D(m;k,l))\ \ge\ 3(R-s),
 \quad R=v_p(m),\quad s=\min(R,v_p(k),v_p(l)).
\end{equation}
At a given power $d=p^i$, $i\ge1$, Legendre's formula assigns to
$Q(m,k)$ the nonnegative integer
\[
 E_d(m,k)=\left\lfloor\frac{2m+k-1}{d}\right\rfloor
 -\left\lfloor\frac{2m+k-1}{2d}\right\rfloor
 -\left\lfloor\frac{k-1}{2d}\right\rfloor
 -\left\lfloor\frac m d\right\rfloor .
\]
If $s<i\le R$, neither $k$ nor $l$ is a multiple of $d$. The
display reduces to $\lfloor(k-1)/d\rfloor\bmod 2$ in $\{0,1\}$.
The two quotients for $k,l$ sum to $2m/d-1$, so exactly one
contributes a unit. The prefactor $m^2/(kl)$ contributes two
more at this power. For $i\le s$ the prefactor contributes zero.

For $i>R$ at most one of $k,l$ is divisible by $d$. If $d\mid k$,
write $k=d(2v+1)$ and $m=td+e$, $1\le e<d$. Then
\[
 E_d(m,k)=1+\left\lfloor\frac{2e-1}{d}\right\rfloor
             -\left\lfloor\frac{d+2e-1}{2d}\right\rfloor=1.
\]
The floors change together at $2e-1=d$. This cancels the loss
from $1/k$, and the argument for $l$ is identical. Summing
proves~\eqref{lev:termval} and also proves the integrality claim
at every odd prime.

We next compare a term with its dilation. Let $e=s+1$ and
$L=3e-\delta_p$. The two unit-product estimates needed below
are proved here. For $x>0$ divisible by $p^e$, write
$S_j(x)=\sum_{1\le i<x,\ p\nmid i}i^{-j}$. Breaking the sum into
blocks of length $p^e$ and permuting the units by multiplication
by $2$ gives $3S_2(x)\equiv0\bmod p^e$. Also
\[
 2S_1(x)=x\sum_{\substack{1\le i<x\\p\nmid i}}\frac1{i(x-i)}
 \equiv-x S_2(x)\pmod {p^{2e}}.
\]
Thus $v_p(S_2(x))\ge e-\delta_p$ and
$v_p(S_1(x))\ge2e-\delta_p$. If $p^s$ divides $A,B$ and
$A\ge B>0$, cancellation of multiples of $p$ gives
\begin{equation}\label{lev:binprod}
 \frac{\binom{pA}{pB}}{\binom AB}
 =\prod_{\substack{1\le i<pB\\p\nmid i}}
 \left(1+\frac{p(A-B)}i\right)\equiv1\pmod{p^L}.
\end{equation}
In fact the linear and quadratic coefficients of the product in
$p(A-B)$ are $S_1(pB)$ and $(S_1(pB)^2-S_2(pB))/2$,
and higher powers already contain $p^{3e}$.

For odd $a$ divisible by $p^s$ set $x=pa$,
$C(a)=\binom{a-1}{(a-1)/2}$ and $h=(p-1)/2$. Over the set
$I=\{1\le i<x/2:p\nmid i\}$ form the units
\[
 P=\prod_{i\in I}(1-x/i),\qquad U=\prod_{i\in I}(1-x/(2i)).
\]
There are $(x-a)/2=ha$ indices in $I$. Splitting the units
between $1$ and $x-1$ into pairs $(i,x-i)$ and then into pairs
$(2i,x-2i)$ gives the same product. The first product is
$(-1)^{ha}P\prod_{i\in I}i^2$ and the second is
$(-1)^{ha}4^{ha}U\prod_{i\in I}i^2$, so $P=2^{x-a}U$.
On the other hand, expansion through degree two gives
\[
 P-U^2\equiv-\frac{x^2}{4}\sum_{i\in I}i^{-2}
 \equiv0\pmod{p^L},
\]
since twice the half sum equals $S_2(x)$ modulo $p^e$. Dividing
by $U$ gives $U\equiv2^{x-a}$, hence $P\equiv4^{x-a}$.
Removing multiples of $p$ from the defining product of $C(x)$
now gives
\begin{equation}\label{lev:morley}
 \frac{C(pa)}{C(a)}=(-1)^h P
 \equiv(-1)^h4^{(p-1)a}\pmod {p^L}.
\end{equation}

The factorials in $Q$ satisfy the exact identity
\[
 Q(m,k)^2=C(2m+k)C(k)
 \binom{2m+k-1}{2m}\binom{2m}{m}.
\]
The first ordinary binomial is
$\frac{k}{2m+k}\binom{2m+k}{2m}$, whose rational prefactor is
unchanged by dilation. Applying \eqref{lev:binprod} twice and
\eqref{lev:morley} twice therefore yields
\[
 \left(\frac{Q(pm,pk)}{Q(m,k)}\right)^2
 \equiv 4^{2(p-1)(m+k)}\pmod{p^L}.
\]
To fix the sign, the product of the factors prime to $p$ in
$(pt+j)!$ reduces to $(-1)^t j!$ modulo $p$ for $0\le j<p$.
In the numerator of $Q(pm,pk)$ the remainder is $p-1$ and in
the three denominator factorials the remainders are $h,h,0$.
The four quotients are exactly the four arguments in $Q(m,k)$,
so the powers of $p$ and the signs of the complete blocks cancel.
The ratio is $(p-1)!/(h!)^2\equiv(-1)^h\bmod p$. Since $p$ is
odd, factoring the difference of squares proves
\[
 \frac{Q(pm,pk)}{Q(m,k)}
 \equiv(-1)^h4^{(p-1)(m+k)}\pmod{p^L}.
\]
Multiplying by the corresponding expression for $l$ cancels the
sign and contributes $4^{4m(p-1)}$, precisely cancelled by the
power of $4$ in $D$. Consequently
\[
 v_p\big(D(pm;pk,pl)-D(m;k,l)\big)
 \ge 3(R-s)+3(s+1)-\delta_p=3(R+1)-\delta_p.
\]
In the sum for $\beta_{pm}$ the terms with $p\nmid k$ also
have $p\nmid l$ and have valuation at least $3(R+1)$ by
\eqref{lev:termval}. All others were just compared bijectively
with the terms for $\beta_m$. Taking $m=up^{r-1}$ finishes the
proof.
\end{proof}

\begin{corollary}\label{lev:euler}
Let $\mu$ denote the M\"obius function and
$\eta_d=d^{-1}\sum_{j\mid d}\mu(j)\beta_{d/j}$. Then
$\eta_d\in\Z[1/2]$ and
$v_p(\eta_d)\ge2v_p(d)-\delta_p$ for each odd prime dividing $d$.
The formal product
\[
 E(z)=\exp\left(\sum_{m\ge1}\frac{\beta_m}m z^m\right)
     =\prod_{d\ge1}(1-z^d)^{-\eta_d}
\]
belongs to $1+z\Z[1/2][[z]]$. With $H_j=\sum_{i=1}^j1/i$,
the exact fixed-value criterion is
\[
 T(p)\equiv4\pmod {p^2}
 \quad\Longleftrightarrow\quad
 \sum_{d\le p/3}\eta_d H_{\lfloor p/(3d)\rfloor}\equiv0\pmod p
 \qquad(p\ {\rm odd}).
\]
\end{corollary}
\begin{proof}
Write $d=p^r u$, $p\nmid u$, $r>0$. Pairing $j$ and $pj$ in
the numerator gives
$\sum_{j\mid u}\mu(j)(\beta_{p^r u/j}-\beta_{p^{r-1}u/j})$.
Theorem~\ref{lev:lift} and division by $d$ give the claimed bound.
At other odd primes integrality follows directly. M\"obius
inversion gives $\beta_m=\sum_{d\mid m}d\eta_d$.
Taking formal logarithms proves the product identity. Each
binomial expansion is integral at every odd prime because
$\binom{x}{j}\in\Z_p$ for $x\in\Z_p$, by continuity from
nonnegative integers. Finally, summing $\beta_m/m$ over
$m\le p/3$ and writing $m=di$ proves the criterion by
Theorem~\ref{lev:criterion}.
\end{proof}
\subsection{A recurrence with unit pivots for the prime test}\label{lev:rec}

The truncated sum in Theorem~\ref{lev:criterion} admits evaluation
over $\F_p$ without divisions at a singular index of the recurrence
for $T$. Write $W_n=(n+1)\beta_{n+1}$ and
$S_n=\sum_{j=0}^n W_j/(j+1)^2$.

\begin{proposition}\label{lev:recurrence}
The initial values are $W_0=1$, $W_1=15/8$ and $W_2=3045/1024$.
For $n\ge1$ we have
\begin{equation}\label{lev:unipivot}
 \begin{aligned}
 4608(n+2)^3 W_{n+2}
 ={}&16(644n^3+4141n^2+8126n+5169)W_{n+1}\\
 &-(2186n^3+33343n^2+72185n+45450)W_n\\
 &-195(2n+1)(3n+1)(3n+2)W_{n-1}.
 \end{aligned}
\end{equation}
For $p\ge5$, the obstruction in \eqref{lev:criterionform} at $w=1$
is $S_{\lfloor p/3\rfloor-1}$ modulo $p$. The divisions needed
through that index all have invertible denominators modulo $p$.
\end{proposition}

\begin{proof}
The initial values follow from \eqref{lev:beta}. The identity
\[
 \frac1{(2b+1)(2c+1)}
 =\frac1{2(n+1)}\left(\frac1{2b+1}+\frac1{2c+1}\right)
 \quad(b+c=n)
\]
and symmetry give $W_n=\sum_{b=0}^n w(n,b)$, where
\[
 w(n,b)=\frac{(3/2)_{n+b}(3/2)_{2n-b}}
 {4^n(2b+1)b!(n-b)!(n!)^2}.
\]
Extend $w(n,b)$ by zero outside the summation range. First set
\[
 \begin{aligned}
 A_n&=3(2n+3)(3n+4)(3n+5)(11n+25),\\
 B_n&=-(946n^4+6583n^3+16980n^2+19247n+8084),\\
 C_n&=32(n+2)^3(11n+14).
 \end{aligned}
\]
We prove $A_nW_n+B_nW_{n+1}+C_nW_{n+2}=0$ for $n\ge0$.
Use the common factor and quotient
\[
 \begin{aligned}
 J(n,b)&=\frac{(3/2)_{n+b}(3/2)_{2n-b}}
 {4^n b!(n+2-b)!(n!)^2},\\
 L(n,b)&=\frac{(n+b+3/2)(2n-b+3/2)(2n-b+5/2)}
 {4(n+1)^2}.
 \end{aligned}
\]
For negative indices use $(3/2)_{-1}=2$ and $(3/2)_{-2}=-4$, by the same
successive ratio. Divide the weighted sum of the three summands
by $J(n,b)$. Cancelling factorials gives $P(b)/(2b+1)$, with
\[
 \begin{aligned}
 P(b)={}&A_n(n+2-b)(n+1-b)+B_n(n+2-b)L(n,b)\\
       &+C_n L(n,b)L(n+1,b).
 \end{aligned}
\]
The factors in the first two terms make this valid also at
$b=n+1,n+2$. For an explicit polynomial check put
$R(b)=\sum_{i=0}^4 r_i b^i/(16(n+1)^2(2n+5))$ with
\[
 \begin{aligned}
 r_4={}&-16(n+2)(11n+14),\\
 r_3={}&4(11n+14)(22n^2+87n+87),\\
 r_2={}&-4(748n^4+5682n^3+15905n^2+19398n+8685),\\
 r_1={}&4664n^5+44744n^4+168136n^3+309605n^2\\
       &+279595n+99156,\\
 r_0={}&-3872n^6-42020n^5-186736n^4-434977n^3\\
       &-560095n^2-377937n-104390.
 \end{aligned}
\]
Multiplying through by the denominator of $R$ and collecting
$b^0,\ldots,b^6$ verifies
\[
 P(b)=(2b+1)\big((n+b+3/2)(n+2-b)R(b+1)
                     -b(2n-b+3/2)R(b)\big).
\]
Indeed the coefficient of $b^j$ in the numerator of $R(b+1)$
is $\sum_{i=j}^4\binom ijr_i$.
Set $G(b)=J(n,b)b(2n-b+3/2)R(b)$ for $0\le b\le n+2$ and
$G(n+3)=0$. Since
\[
 \frac{J(n,b+1)}{J(n,b)}
 =\frac{(n+b+3/2)(n+2-b)}{(b+1)(2n-b+1/2)}
 \quad(0\le b<n+2),
\]
the weighted sum of the summands is $G(b+1)-G(b)$, including the
upper boundary where $n+2-b=0$. Both endpoint values vanish.
This proves the claimed relation by summation.

The coefficient $C_n$ has a potentially inconvenient factor
$11n+14$. Multiply the relation at $n$ by $144$ and add $65$
times the relation at $n-1$. Each coefficient is now divisible
in $\Z[n]$ by $11n+14$. Dividing gives \eqref{lev:unipivot}.
Finally $4608=2^9\,3^2$, and all indices $j+1$ used in $S_n$
are at most $\lfloor p/3\rfloor$. This proves the unit assertion
and Theorem~\ref{lev:criterion} gives the stated residue.
\end{proof}

For simultaneous evaluation, retain the vector
$(W_{n-1},W_n,W_{n+1},S_n)^{\mathsf T}$ starting at $n=1$,
with $S_1=47/32$. Put $d_n=4608(n+2)^3$ and denote the
coefficients of $W_{n-1},W_n,W_{n+1}$ on the right of
\eqref{lev:unipivot} by $a_n,b_n,c_n$. The step to $n+1$ is
multiplication by
\[
 \frac1{d_n}
 \begin{pmatrix}
 0&d_n&0&0\\
 0&0&d_n&0\\
 a_n&b_n&c_n&0\\
 0&0&4608(n+2)&d_n
 \end{pmatrix}.
\]
The last row adds $W_{n+1}/(n+2)^2$. In a half-open interval
$[i,j)$ of state indices, retain the incoming numerator and
denominator modulo the product of primes with
$i\le\lfloor p/3\rfloor-1<j$. Split the interval at $k$.
The left subinterval inherits the incoming vector reduced
modulo its prime product. The right subinterval receives the
product of steps $i,\ldots,k-1$ applied to that vector, reduced
modulo its own prime product. These reductions preserve each
requested residue because the respective products divide the
parent modulus. At a leaf only one division by a unit per prime
remains. The primes $3,5$ both give $S_0=1$ directly.

The recurrence calculation in \texttt{harmonic.cpp} covers
$155\,804$ odd primes through $2\,100\,000$. Its only zero
residues occur at $59$ and $5581$. All $148\,932$ odd-prime
obstructions through $2\,000\,000$ agree with those obtained by
reducing the earlier table of $T(p)\bmod p^3$. The script
\texttt{verify.py} also
checks the polynomial identity and the pivot cancellation
symbolically, and compares each coefficient in
\eqref{lev:criterionform} with \eqref{lev:marked} at all odd primes
below $200$.

This computation and the lift of Theorem~\ref{lev:lift} concern
the fixed obstruction and its harmonic coefficients. They give
neither an infinitude theorem for zeros of the truncated sums
nor a zero-density bound for these zeros. Both clauses of
Conjecture~\ref{conj:future11} remain open here.

\section{Level eleven with an increasing set of prescribed primes}
\label{sec:progressIV16}
Let $D_p(a)=T_a(p)-4-a$ as in the proof of
Theorem~\ref{th:translatedlaw13}. We can keep all the local
data for $a=0$ on a growing initial segment, while proving a
limit law beyond that segment.

\begin{theorem}\label{th:progressIV16}
Let $L=L(H)\to\infty$ satisfy
$M=\log\log H-\log\log L\to\infty$. Take any integer $a_0$
and any positive integer $q$ supported on primes $p\le L$.
Choose $n$ uniformly on any interval of $H$ consecutive integers
and set $a=a_0+qn$. Put
\[
 W=\#\{L<p\le\sqrt H:p^2\mid D_p(a)\}.
\]
Uniformly in the choice of the progression and interval,
\[
 \mathbb E W=M-\log 2+o(1),\qquad
 (W-M)/\sqrt M\ \longrightarrow\ \mathcal N(0,1)
 \quad\text{in distribution}.
\]
With probability tending to one, every hit in this interval
has $p$-adic valuation exactly two. One can simultaneously require
$a_0=0$ and $q$ divisible by an arbitrary prescribed power of
each prime up to $L$.
\end{theorem}
\begin{proof}
\emph{Step 1. Counting simultaneous hits.}
For any squarefree product $d$ of primes above $L$ the map
$n\mapsto a_0+qn$ is bijective modulo $d^k$ for every $k\ge2$.
The digit calculation in Theorem~\ref{th:translatedlaw13}
gives exactly $p$ roots of $D_p$ modulo $p^k$, since the
derivative is $-1$ modulo $p$ and every first digit is a root.
The simultaneous event therefore occupies $d$ classes of $n$
modulo $d^k$ and has probability $d^{1-k}+O(d/H)$.
For single primes up to $\sqrt H$ the total error is at most
$\pi(\sqrt H)/\sqrt H=o(1)$. At $k=2$ the prime harmonic
sum gives
\[
 \sum_{L<p\le\sqrt H}1/p=\log\log\sqrt H-\log\log L+o(1)
 =M-\log 2+o(1).
\]
At $k=3$ the sum of the main terms is bounded by
$\sum_{j>L}j^{-2}=o(1)$, which proves the valuation claim.

\emph{Step 2. Truncation.}
Put $y=H^{1/M}$. Since $\log H/\log L=e^M$, eventually
$L<y<\sqrt H$. The discarded part of $W$ has expectation
$\log M-\log 2+o(1)=o(\sqrt M)$, so Markov's inequality
makes it negligible on the claimed scale.

\emph{Step 3. Moments.}
Replace the indicators for $L<p\le y$ by independent Bernoulli
variables of means $1/p$. For any fixed $j\ge1$, expansion of
the $j$th raw moment has at most $y^j$ terms, and the product
of the distinct primes in each term is at most $y^j$.
Step 1 bounds the total error by $O_j(y^{2j}/H)$, still
$o(1)$ after multiplication by any fixed power of $M$.
Thus the centered and scaled moments agree up to $o(1)$.
For the independent sum both mean and variance are
$M-\log M+o(1)$ since $\sum_{p>L}p^{-2}=o(1)$.
Its cumulants of each fixed order $r\ge3$ are $O_r(M)$:
the coefficient of $t^r$ in
$\log(1+(e^t-1)/p)$ is $O_r(1/p)$. After scaling by
$M^{-r/2}$ they vanish, whereas the first two normalized
cumulants tend to zero and one. The moment--cumulant formula
and moment determinacy of the normal distribution now give
the Gaussian limit. Step 2 restores the entire range.

Finally the polynomial $D_p$ has integer coefficients. Taking
$p^{k_p}\mid q$ fixes $D_p(a)\bmod p^{k_p}$ at $D_p(a_0)$
for every $p\le L$. No estimate above depends on the size of $q$.
\end{proof}
The new hits tend to infinity in probability and occupy a
proportion tending to zero among primes up to $\sqrt H$,
since $M\le\log\log H$ eventually and $L=H^{o(1)}$.
These statements vary the translation with $H$. Even preserving
every prescribed initial segment gives no conclusion at the
single translation $a=0$ in Conjecture~\ref{conj:future11}.

\section{Prescribed valuations and gaps between translated hits}
\label{sec:lawIV17}

Theorem~\ref{th:progressIV16} counts hits up to $\sqrt H$.
On the shorter range $z=H^{o(1)}$ one may keep the entire list
of primes, the depths of the congruences and even the first digit
of the translation at every hit. Our comparison is an instance of
the sieve approach to the Kubilius model. For total variation
in the classical setting see Tenenbaum~\cite{TenIV17}, for
joint Poisson estimates see Ford~\cite{FordIV17}, and for the
general theory of sequences with a positive level of distribution
see Gorodetsky~\cite{GorIV17}. Here the congruences
have one root above each of $p$ first digits, and their defining
polynomial may vary with the prime. We give the sieve argument
explicitly to obtain a relative estimate for rare events.

\subsection{A comparison for entire lists}

Choose $n$ uniformly from any interval of $H$ consecutive integers
and put $a=a_0+qn$, where $q\ge1$. Take any subset $\mathcal P$
of the primes at most $z\ge2$ that do not divide $q$. For each
such prime take any integral Laurent polynomial $g_p$ and put
\[
 D_p(a)=\CT(g_p+a)^p-\CT(g_p+a),\qquad
 V_p=v_p\big(D_p(a)-p\xi_p(a\bmod p)\big),
\]
where $\xi_p$ is any fixed map from $\F_p$ to $\Z_p$ and
$v_p(0)=+\infty$. At level eleven take $g_p=f,\ \xi_p=0$.
We call $V_p\ge2$ a hit and record the mark $a\bmod p$
only on a hit. Write
\[
 u=\log H/\log z,\qquad
 \varepsilon(H,z)=\exp\big(-c\min(u\log u,\log H)\big)
\]
for a sufficiently small absolute constant $c>0$ and $u$ sufficiently
large. Define the independent model by taking independent integer
variables $V_p^*$ with
\[
           \Pr(V_p^*\ge k)=p^{1-k}\qquad(k\ge1),
\]
and on each hit attaching an independent uniform mark in $\F_p$.

\begin{theorem}\label{th:lawIV17}
The total variation distance between the marked lists in the two
models is $O(\varepsilon(H,z))$. The bound is uniform in all the
choices above. The following stronger relative estimate holds for
individual prescriptions. On a subset $S\subseteq\mathcal P$ require
$V_p=k_p$ or $V_p\ge k_p$, with $k_p\ge2$, and require the mark
to lie in any nonempty set $A_p\subseteq\F_p$. On a disjoint subset
$B$ require no hits. If
\[
                         \prod_{p\in S}p^{k_p}\le H^{1/8},
\]
the probability is
\begin{equation}\label{eq:prescribeIV17}
 (1+O(\varepsilon(H,z)))
 \prod_{p\in S}\frac{|A_p|}{p^{k_p}}
 \prod_{\substack{p\in S\\\text{equality required}}}(1-1/p)
 \prod_{p\in B}(1-1/p).
\end{equation}
All other primes are unrestricted.
\end{theorem}

\begin{proof}
\emph{Step 1. The local count.}
In characteristic $p$ the constant term of a $p$th power is the
$p$th power of the constant term. Thus $D_p(a)$ is divisible by $p$.
The derivative in $a$ is $p\,\CT(g_p+a)^{p-1}-1$. Keeping the first
digit fixed makes the target $p\xi_p$ constant. The digit calculation
of Theorem~\ref{th:translatedlaw13} gives one solution modulo $p^k$
above each first digit for every $k\ge1$. Multiplication by $q$
and addition of $a_0$ permute these residue classes of the input.

Write $E$ for the prescription on $S$ and $\rho$ for its model
probability, the first two products in \eqref{eq:prescribeIV17}.
For squarefree $d$ supported on $B$ require additionally a hit
at each prime dividing $d$. Expanding each equality of depths as
a difference of two tail conditions gives at most $2^{|S|}$
terms. In each term the Chinese remainder theorem gives
$d\prod_{p\in S}|A_p|$ residue classes, with possible different
moduli across terms. Each class has probability differing from
its reciprocal modulus by at most $1/H$. Consequently
\begin{equation}\label{eq:crtIV17}
 \Pr(E,\ V_p\ge2\ \text{for }p\mid d)
  =\rho/d+O\left(2^{|S|}d\prod_{p\in S}|A_p|/H\right).
\end{equation}
After division by $\rho$, the error is at most
\[
 \frac dH\,4^{|S|}\prod_{p\in S}p^{k_p}
 \le \frac dH\left(\prod_{p\in S}p^{k_p}\right)^2
 \le dH^{-3/4}.
\]

\emph{Step 2. Truncation in separate prime ranges.}
For $j=0,1,\ldots$ partition $B$ into
$B_j=B\cap(z^{2^{-j-1}},z^{2^{-j}}]$, omitting empty sets.
There are $O(1+\log\log(3z))$ nonempty sets.
The prime harmonic estimate gives
$\sum_{p\in B_j}1/p\le C_0$ with an absolute constant,
also when the lower endpoint is below two. Hence
$P_j=\prod_{p\in B_j}(1-1/p)\ge e^{-2C_0}$,
using $\log(1-x)\ge-2x$ for $0\le x\le1/2$.

Let $N_j$ be the number of hits in $B_j$, put
$m=\lfloor u/128\rfloor$ and $r_j=2(m+j)$. Set
\[
 I_j=\ind_{\{N_j=0\}},\quad
 U_j=\sum_{i=0}^{r_j}(-1)^i\binom{N_j}{i},
 \qquad R_j=\binom{N_j}{r_j}.
\]
The alternating partial sums for positive $N$ equal
$(-1)^r\binom{N-1}r$ by Pascal's identity. Thus
$0\le U_j-I_j\le R_j$. In particular
\[
 \prod_j U_j-\sum_j R_j\prod_{i\ne j}U_i
               \ \le\ \prod_j I_j\ \le\ \prod_j U_j .
\]
To obtain the left inequality replace the factors $I_j$ one
at a time and bound all remaining nonnegative factors by $U_i$.

Under the independent law, denoting expectation by $\mathbb E_*$,
\[
 0\le\mathbb E_*U_j-P_j\le\mathbb E_*R_j
   \le C_0^{r_j}/r_j!\le(e C_0/r_j)^{r_j}.
\]
Indeed the ordered expansion of the $r_j$th power of the harmonic
sum contains every distinct subset $r_j!$ times. The sum of
$\mathbb E_*R_j/P_j$ over $j$ is $O(\exp(-c_1u\log u))$
for an absolute $c_1>0$. For large $u$ consecutive bounds
$C_0^{r_j}/r_j!$ decrease by at least a factor two.
By independence of the blocks, both bounding expressions have
expectation $\prod_j P_j$ times $1+O(\exp(-c_1u\log u))$.
For the upper product use $1+x\le e^x$, and for the subtracted
sum use $\mathbb E_* U_j\ge P_j$.

\emph{Step 3. Transfer of the bounds.}
Each expanded product involves only squarefree $d$ with
\[
 \log d\le(\log z)\sum_{j\ge0}r_j2^{-j}
      =(4m+4)\log z\le(\log H)/8
\]
for sufficiently large $u$. Within a single product every subset
occurs at most once. Multiply the two bounds by $\ind_E$, take
expectations and apply \eqref{eq:crtIV17}. The terms $\rho/d$
give precisely the independent expectations times $\rho$.
Dividing by $\rho$, the total additional error is at most
\[
 O\left((1+\log\log(3z))H^{-3/4}
                        \sum_{d\le H^{1/8}}d\right)
 \ll (1+\log\log(3z))H^{-1/2}.
\]
Finally $\prod_j P_j\gg(\log(3z))^{-2}$ by the same logarithmic
inequality and the prime harmonic estimate. Even after division
by this product the error is $O(H^{-1/3})$. This proves the
relative estimate.

\emph{Step 4. Controlling all remaining lists.}
In the independent model define
$Y=\prod_{p\in\mathcal P,\ V_p^*\ge2}p^{V_p^*}$.
For $0<\alpha\le1/4$, using $e^x-1\le xe^x$ for $x\ge0$,
\begin{align*}
 \log\mathbb E_* Y^\alpha
 &\le\sum_{p\le z}\sum_{k\ge2}p^{1-k}(p^{\alpha k}-1)\\
 &\le\alpha\sum_{p\le z}(\log p)
                       \sum_{k\ge2} k p^{1-k+\alpha k}
 \ll \alpha z^{2\alpha}\log z .
\end{align*}
For the last step factor out $p^{-1+2\alpha}$, sum the remaining
series using $p^{-1+\alpha}\le2^{-3/4}$ and apply
$\sum_{p\le z}(\log p)/p\ll\log z$ from the Chebyshev bound by
partial summation. Take
$\alpha=\min(1/4,(\log u)/(4\log z))$. Then $z^{2\alpha}\le\sqrt u$,
so the last bound is $o(\alpha\log H)$ uniformly as $u\to\infty$.
Markov's inequality gives
\[
 \Pr_*(Y>H^{1/8})\le\exp(-\alpha\log H/16)
                         \ll\varepsilon(H,z).
\]
On every complete finite marked list of cost at most $H^{1/8}$
use \eqref{eq:prescribeIV17} with single marks, exact depths and
all remaining primes in $B$. The sum of absolute errors is
$O(\varepsilon(H,z))$ since their independent masses sum to at
most one. By subtraction from one, all remaining lists together
have actual mass $O(\varepsilon(H,z))$, including infinite depths.
This proves the assertion for total variation, defined as the
supremum of the probability difference in absolute value over events.
\end{proof}

\begin{remark}
When $\xi_p=0$ and $g_p$ satisfies Proposition~3.1\,\cite{P05},
a hit is equivalent to the congruence at every index modulo $p^2$.
If zero is in the Newton polytope, adding $a$ can only preserve
or shrink it and retains the nonzero vertices. If zero is outside,
no positive number of support vectors adds to zero by convexity,
so $\CT(g_p+a)^n=a^n$ and the equivalence follows directly by
factoring $(a^p)^n-a^n$. The zero polynomial also gives this
scalar case. Depths above two here refer only to the test at
index one.
\end{remark}

\subsection{The first hit and successive gaps}

\begin{corollary}\label{cor:gapsIV17}
Let $L\to\infty$, $u\to\infty$ and
$W=\log\log z-\log\log L\to\infty$. Use every prime in $(L,z]$
and suppose none divides $q$. Let $P_1<P_2<\cdots$ list the hits
in this window, with $P_1=+\infty$ for an empty list.
Uniformly for $0\le t\le W$,
\[
  \Pr(\log\log P_1-\log\log L>t)
 =e^{-t}\left(1+O\left(\varepsilon(H,z)+1/\log L\right)\right).
\]
For any prescribed set of $j\le u/16$ hit primes in the window,
the probability of exactly that set is
\[
 (1+O(\varepsilon(H,z)+1/\log L))e^{-W}
          \prod_{p\ \text{prescribed}}\frac1{p-1}.
\]
For each fixed $0<\eta<1$, the initial
$\lfloor(1-\eta)W\rfloor$ gaps on the $\log\log$ scale, starting
from $L$, can be coupled to independent exponential variables
of mean one so that, with probability tending to one, all these
gaps exist and the largest absolute difference is $O(1/\log L)$.
\end{corollary}
\begin{proof}
For $L\le x\le z$ put
$\Lambda(x)=\sum_{L<p\le x}-\log(1-1/p)$.
The classical Mertens estimate gives
\[
 \Lambda(x)=\log\log x-\log\log L+O(1/\log L).
\]
Indeed the error from the terms beyond $1/p$ is $O(1/L)$.
For the harmonic estimate, the identity
$\log(n!)=\sum_{p^a\le n}\lfloor n/p^a\rfloor\log p$
and the Chebyshev bound give
$\sum_{p\le n}(\log p)/p=\log n+O(1)$ after division by $n$.
The powers with $a\ge2$ cost $O(\sum_p(\log p)/p^2)$ and
the floors in the first powers cost $O(1)$.
Partial summation with $1/\log x$ gives the asserted interval
estimate, since $\int_L^\infty dx/(x\log^2 x)=1/\log L$.

Apply \eqref{eq:prescribeIV17} to no hits up to
$x=\exp(e^t\log L)$, then use $\exp(-\Lambda(x))$.
For a specified hit list the cost is at most $z^{2j}\le H^{1/8}$.
Replacing the no-hit probability by the hit probability at each
selected prime contributes $(1/p)/(1-1/p)=1/(p-1)$.

For the coupling, divide $[0,\Lambda(z)]$ in prime order into
intervals of lengths $-\log(1-1/p)$. In a rate-one Poisson
process the indicators of nonempty intervals are independent
with probabilities $1/p$. The chance of two or more arrivals
in any interval is at most the sum of half the squared lengths,
which is $O(1/L)$ by the second factorial moment. Couple these
indicators to the actual hit list using Theorem~\ref{th:lawIV17}.
Explicitly match the smaller of the two masses at each possible
list and sample the residual masses separately. This costs at most
$O(\varepsilon(H,z))$ in failure probability.
The Poisson count has mean and variance $\Lambda(z)=W+O(1/\log L)$,
so by Chebyshev's inequality it reaches $\lfloor(1-\eta)W\rfloor$
except with probability $O_\eta(1/W)$. On success each arrival
time differs from the corresponding $\log\log P_i-\log\log L$
by at most the length of its interval plus $O(1/\log L)$.
Taking consecutive differences at most doubles the uniform error.
The Poisson interarrival times are independent mean-one exponentials.
\end{proof}

In particular, one may set $a_0=0$ and include arbitrary prescribed
powers of all primes up to $L$ in $q$, keeping all those digits
of the original level-eleven defects. The sample still varies $n$.
Neither infinitude nor relative density zero for $a=0$ follows
from this law. Both clauses of Conjecture~\ref{conj:future11}
remain open.

\section{Recovering a fixed translation from polynomial samples}
\label{sec:IVlaw18}

The comparison in Theorem~\ref{th:lawIV17} uses a linear
translation. A polynomial with a critical point can retain the
value at a prescribed translation in its mean. A correlation at
a prime-dependent lag isolates that value exactly.
For the level-eleven polynomial $f$ of (2.1)\,\cite{P05} write
\[
 D_p(a)=\CT(f+a)^p-4-a,\qquad
 I_{p,k}(a)={\bf1}_{p^k\mid D_p(a)},\qquad I_p=I_{p,2}.
\]
By (2.2)\,\cite{P05}, $I_p(0)$ is the indicator in
Conjecture~\ref{conj:future11}. Put $N_0(X)=\sum_{p\le X}I_p(0)$.
In this section $X\ge3$ is integral and
$\langle F\rangle_H=H^{-1}\sum_{n=1}^H F(n)$.

\subsection{Critical residues at the second digit}

\begin{proposition}\label{prop:IVcrit18}
Let $P\in\Z[t]$. For a prime $p$ set
\[
 C_p=\{0\le r<p:P'(r)\equiv0\bmod p\},\qquad
 c_p=|C_p|,\qquad b_p=\sum_{r\in C_p}I_p(P(r)).
\]
Then
\begin{align}
 \langle I_p(P(n))\rangle_{p^2}
 &=\frac{p-c_p}{p^2}+\frac{b_p}{p},\label{eq:IVcrit18}\\
 I_p(P(n))I_p(P(n+p))
 &=\sum_{r\in C_p}{\bf1}_{n\equiv r\bmod p}I_p(P(r)).
 \label{eq:IVcorr18}
\end{align}
These identities also hold for the family in
Section~\ref{sec:lawIV17} with the digit correction
$p\xi_p(a\bmod p)$ subtracted in the test.
\end{proposition}

\begin{proof}
At each integer $a$, $D_p(a)\equiv0\bmod p$ by the Frobenius
identity for Laurent polynomials and the integrality of their
coefficients. As polynomials,
\[
 D'_p(a)=p\,\CT(f+a)^{p-1}-1\equiv-1\bmod p .
\]
In the general family the same formulas hold with $g_p$ in
place of $f$ and its own constant term. A digit correction
has the same value at arguments congruent modulo $p$.
For $n=r+pj$, the binomial theorem gives
\begin{align*}
 P(n)&\equiv P(r)+pjP'(r)\pmod{p^2},\\
 D_p(P(n))&\equiv D_p(P(r))-pjP'(r)\pmod{p^2}.
\end{align*}
If $r\notin C_p$, the congruence
$jP'(r)\equiv D_p(P(r))/p\bmod p$ has exactly one solution
modulo $p$. It cannot hold at both $j$ and $j+1$.
If $r\in C_p$, it holds for every $j$ precisely when
$I_p(P(r))=1$ and otherwise holds for none.
There are consequently $p-c_p+pb_p$ successful classes
modulo $p^2$. Dividing by $p^2$ proves \eqref{eq:IVcrit18},
and the comparison of consecutive $j$ proves \eqref{eq:IVcorr18}.
\end{proof}

For instance, with $P(t)=a+(t^2-1)^2$ and odd $p$, the distinct
critical residues are $0,1,-1$. The two quantities recovered by
the mean and the lag count therefore involve
$b_p=I_p(a+1)+2I_p(a)$. Critical residues with the same image
must be counted with their multiplicity in this sum.

\subsection{Two equivalent average tests for the level-eleven question}

Define
\begin{align*}
 A(X,H)&=\sum_{2<p\le X}p\left(
   \langle I_p(n^2)\rangle_H-\frac1p+\frac1{p^2}\right),\\
 B(X,H)&=\sum_{2<p\le X}p
           \langle I_p(n^2)I_p((n+p)^2)\rangle_H .
\end{align*}

\begin{theorem}\label{th:IVlaw18}
For $H\ge1$,
\begin{align*}
 |A(X,H)-(N_0(X)-1)|&\le\frac{2}{H}\sum_{2<p\le X}p^2,\\
 0\le N_0(X)-1-B(X,H)&\le\frac1H\sum_{2<p\le X}p.
\end{align*}
The first error vanishes if $H$ is a multiple of
$\prod_{2<p\le X}p^2$. There is also the exact identity, for
every $H\ge X$,
\[
 N_0(X)=1+\sum_{2<p\le X}
       \frac{\sum_{n=1}^H I_p(n^2)I_p((n+p)^2)}{\lfloor H/p\rfloor}.
\]
Either $F(X)=A(X,X^3)$ or $F(X)=B(X,X^2)$ gives the following
two separate equivalences.
\begin{enumerate}
\item Infinitely many primes satisfy the level-eleven condition
if and only if $F(X)\to+\infty$.
\item The primes satisfying that condition have relative density
zero if and only if $F(X)=o(\pi(X))$.
\end{enumerate}
\end{theorem}

\begin{proof}
For odd $p$, $P(t)=t^2$ has only the critical residue zero.
Proposition~\ref{prop:IVcrit18} gives
\[
 \langle I_p(n^2)\rangle_{p^2}
 =\frac1p-\frac1{p^2}+\frac{I_p(0)}p .
\]
At $p=2$ the derivative vanishes identically modulo two, so
we instead use $T(2)=28$ and $I_2(0)=1$ directly.
For each odd prime the number of successful classes is
$p-1+pI_p(0)<2p$. A class modulo $p^2$ occurs in $[1,H]$
within one of $H/p^2$ occurrences, with exact equality when
$p^2\mid H$. The error in the local mean is therefore at most
$2p/H$. Multiplication by $p$ and summation prove the first bound.

For the second average, \eqref{eq:IVcorr18} reduces pointwise to
\[
 I_p(n^2)I_p((n+p)^2)={\bf1}_{p\mid n}I_p(0).
\]
Summing over $n$ gives exactly $\lfloor H/p\rfloor I_p(0)$.
Dividing by the floor gives the stated identity when $H\ge X$.
Multiplying instead by $p/H$ incurs a deficit between zero and
$p/H$ for each prime. This proves the second bound.
The prime number theorem bounds the respective errors at the
chosen lengths by $2\pi(X)/X$ and $\pi(X)/X$, both $o(1)$.
In particular the first mean also works at length $X^5$.
Thus $F(X)=N_0(X)-1+o(1)$ in either case. The counting function
$N_0(X)$ is nondecreasing, so unboundedness is equivalent to
divergence. Division by $\pi(X)$ gives the other equivalence.
\end{proof}

\subsection{Higher powers and arbitrary prescribed translations}

Fix integers $m\ge k\ge2$, $a\in\Z$, and take $p\nmid m$.
With $P(t)=a+t^m$ we have
\begin{align*}
 \langle I_{p,k}(P(n))\rangle_{p^k}
   &=\frac{p-1}{p^k}+\frac{I_{p,k}(a)}p,\\
 I_{p,k}(P(n))I_{p,k}(P(n+p))
   &={\bf1}_{p\mid n}I_{p,k}(a).
\end{align*}
Indeed a nonzero first digit $r$ has $P'(r)=mr^{m-1}$ a unit.
At each step $j=1,\ldots,k-1$, replacing $n$ by $n+p^jv$
changes $D_p(P(n))$ by $-p^jvP'(r)$ modulo $p^{j+1}$.
If the previous value is divisible by $p^j$, division by $p^j$
therefore determines exactly one next digit $v\bmod p$.
This gives $p-1$ successful classes over nonzero first digits.
None can give success at both arguments, already by the test
modulo $p^2$. Over the zero first digit, $n^m$ and $(n+p)^m$
are both divisible by $p^k$, so all $p^{k-1}$ classes have
the fixed outcome. This proves the formulas. The finite set
$p\mid m$ can always be counted separately.

The script \texttt{IV\_law18.py} checks the local identities on
complete periods and compares the finite averages with the direct
prime count. The exact lag identity explains a limitation of this
transfer. The two tests at a given prime retain the same unknown
fixed hit. Treating them as independent would discard the term
which the correlation is designed to recover. Both clauses of
Conjecture~\ref{conj:future11} remain open here.

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P11} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{IV_Frobenius_Defects_EN}.
Selected files in that directory are
\path{checks14/harmonic.cpp},
\path{checks14/verify.py}.
Additional entry points are \path{Verification/R18/IV_law18.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

The recurrence implementation \texttt{harmonic.cpp} and the
symbolic checks in \texttt{verify.py} concern the prime test in
Section~\ref{lev:rec}. The program \texttt{IV\_law18.py} in
\texttt{Verification/R18} compares complete residue periods
and finite polynomial samples with the direct count. These
computations have finite ranges.

For the earlier scripts, unpack the R14 archive and start in
\texttt{IV\_Frobenius\_Defects\_EN}. See \texttt{checks14}.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.

\end{document}